\documentclass[11pt]{article}
\usepackage[margin=.93in]{geometry}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\title{When a second null window cuts off negative energy:\\ a sharp crossover under two total-energy moments}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\small \texttt{teller.lin@outlook.com}\\ \small \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{22 December 2026 (Revision 3; disclosure and citations updated 26 December 2026)}
\begin{document}
\maketitle
\begin{abstract}
For the massive scalar, charge-neutral Dirac and physical Proca
fields in four-dimensional Minkowski space, we add a second null
averaging window of width \(\epsilon\) to the fixed null-plane
observable of P-203. We retain its bounds on the first and second
moments of the total laboratory Hamiltonian. As the second moment
cap \(B\) grows and the new window shrinks, the sharp negative
infimum is proportional to the square root of the logarithm of
the smaller of the measurement cutoff \(\epsilon^{-1}\) and
the budget cutoff \((B/E)\log[B/(mE)]\), up to a bounded term
inside the logarithmic asymptotic. The Proca coefficient is
\(\sqrt3\) times that of either scalar or Dirac. In the
logarithmic competition window the coefficient of
\(\log\log[B/(mE)]\) is the smaller of the two window exponents.
No momentum support bound is imposed on the admissible states;
matching trials obey the full second moment, including its
two-particle cross term.
For the scalar at fixed crossover ratio we resolve the bounded
term for the vacuum-plus-pair class. A physical vacuum--two--four
particle superposition improves that term strictly under the same
full energy budgets. An energy-dependent square then proves that
this improved bounded term is exact over all scalar, Dirac and
Proca sectors, uniformly along joint limits of the two cutoffs, including the plane.
\end{abstract}

\section{Observable and result}
Use \(x^\pm=t\pm z\), \(y=(x_1,x_2)\),
\(\partial_+=(\partial_t+\partial_z)/2\). Fix real nonnegative
normalized \(f,h,w\) in \(C_c^\infty(\mathbb R)\),
\(C_c^\infty(\mathbb R^2)\), \(C_c^\infty(\mathbb R)\),
respectively. Put \(w_\epsilon(x)=\epsilon^{-1}w(x/\epsilon)\);
\(\epsilon=0\) means the null-plane form. On the same smooth finite
Fock-sector core as P-203 \cite{TaoP203}, set
\[
 Q_\epsilon=\int f(x^+)w_\epsilon(x^-)h(y)\,
                   :T_{++}:(x^+,x^-,y)\,dx^+dx^-d^2y .
\]
This uses the scalar minimal tensor, symmetric Dirac tensor
(oriented as in P-203), and physical Proca Hilbert tensor.
Fix positive \(m,E\); \(H\) is the total laboratory Hamiltonian
with vacuum energy zero. Let \(I_X(E,B;\epsilon)\) be the
infimum on normalized vectors with
\(\langle H\rangle\le E,\langle H^2\rangle\le B\);
the Dirac vectors are charge neutral. There is no uniform
particle-number or momentum cutoff. All statements use forms.
The setting is a budget-constrained optimization, not the
state-independent double-smeared inequality of
Fliss, Freivogel and Kontou \cite{FFK}, the free Dirac double-smeared bound of Fragoso and Guo \cite{FG}, or the state-independent semi-local QNEIs of Fliss and Rolph \cite{FR}. Those works establish lower bounds with different assumptions or observables; here the two moments of the laboratory Hamiltonian are part of the admissible class, and the target is its sharp joint-cutoff asymptotic infimum, including the finite crossover term.

\textbf{Theorem.} Write
\[
 L=\log\frac{B}{mE},\qquad T_B=(B/E)L,\qquad
 U=\min(T_B,\epsilon^{-1}),\qquad \mathcal L=\log(U/m)
\]
with \(\epsilon^{-1}=\infty\) for the plane. As \(B\to\infty\)
and \(\epsilon\to0\) on any joint path (including the plane),
uniformly along these limits,
\[
 I_X(E,B;\epsilon)
   =-\frac{\|f''\|_2\|h\|_2}{\pi}
       \sqrt{\frac{\rho_X E}{60}}\,
                  \sqrt{\mathcal L+O(1)},\qquad
 \rho_{\mathrm{scalar}}=\rho_{\mathrm{Dirac}}=1,\quad
 \rho_{\mathrm{Proca}}=3 .
\]
The \(O(1)\) may depend on the fixed windows, mass, and \(E\),
not on how \(B,\epsilon\) approach their limits.
In particular if \(\epsilon B/E=L^{-\kappa}\), at fixed real
\(\kappa\),
\[
        \mathcal L=L+\min(1,\kappa)\log L .
\]
This leading-order theorem alone does not resolve the bounded term at equality of the cutoffs; Sections 5 and 6 give its refinement. Neither statement determines the exact minimizing state at finite budgets or applies to an arbitrary different stress tensor. The result for \(w_\epsilon\) is not an equivalence of
this spacetime average with an energy-cut state class.

\section{Reduction to two positive-energy scales}
Let \(u=(\omega-k_z)/2>0\) and let \(v\) denote the same
coordinate for the second particle. Write \(s=u+v\),
\(P=p+q\), \(S=\omega_i+\omega_j\), where
\(\omega_i=u+(m^2+|p|^2)/(4u)\). The conjugate positive
frequency on the second null axis for the pair is \(V=S-s\).
Thus the plane pair kernel of P-203 is multiplied by
\(\widehat w(\pm\epsilon V)\); the sign depends on the
creation convention, and its squared modulus is
\(A(\epsilon V)=|\widehat w(\epsilon V)|^2\).
In a number term it is instead the difference of the two
second-null frequencies. In particular \(|\widehat w|\le1\).
The Proca one-particle map of P-203 is pointwise in the
physical momentum and factors all three field amplitudes
into scalar amplitudes \(-iu\) times a common mode phase,
before any smearing. The phase on reinstating \(x^-\)
is common to the three rows and commutes with the map.
The form equivalence to three independent scalar channels
therefore remains exact with the same \emph{joint}
\(H_\Sigma,H_\Sigma^2\) constraints.

For one scalar channel and the Dirac pair respectively, the
exact square of the plane pair kernel integrated at fixed
\(u,v,P\) is \(d\mu_X\,dS\) on \(S\ge S_0\), where
\[
 S_0=s+\frac{m^2s}{4uv}+\frac{|P|^2}{4s}\ge 2m,\qquad
 S=S_0+\frac{s}{4uv}|p-uP/s|^2 .
\]
For Fourier transforms with no prefactor and plane
windows \(F(s),G(P)\), the fixed measures are
\[
 \begin{split}
 d\mu_{\rm S}&=\frac{\pi}{(2\pi)^6}
       \frac{u^2v^2}{s}|F(s)G(P)|^2\,du\,dv\,d^2P,\\
 d\mu_{\rm D}&=\frac{2\pi}{(2\pi)^6}
       \frac{uv(u-v)^2}{s}|F(s)G(P)|^2\,du\,dv\,d^2P .
 \end{split}
\]
Indeed the scalar kernel squared is
\(uv|FG|^2/[4(2\pi)^6]\); in the ordered Dirac convention
the projected spin trace gives \((u-v)^2|FG|^2/[2(2\pi)^6]\).
In both, the relative transverse Jacobian is \(4\pi uv\,dS/s\).
Their masses are \(M_{\rm S}=\|f''\|_2^2\|h\|_2^2/(480\pi^2)\)
and \(M_{\rm D}=2M_{\rm S}\); use \(nM_{\rm S}\) for
\(n\) scalar channels. Integrating powers of \(u\) over
\(0<u<s\) gives \(s^5/30\) in both cases before the \(1/s\)
factor and the differing overall constants.
The profiles are Schwartz in momentum, and the factors of
\(uv\) cancel the endpoint singularities of \(S_0\),
so \(\int(s+S_0)\,d\mu<\infty\).
In the following, \(\mu\) is the applicable measure, including
\(n\) for the scalar channels, and \(M=\mu(1)\).

\paragraph{Uniform estimate.}
For \(R/m\) and \((m\epsilon)^{-1}\) large and a fixed smooth
cutoff \(0\le\chi\le1\) equal to 1 on \([0,1/2]\) and
zero on \([1,\infty)\), both \(j=1,2\) give
\[
 J_j(R)=\int d\mu\int_{S_0}^\infty
    \frac{A(\epsilon(S-s))\,\chi(S/R)^j}{S}\,dS
       =M\log\!\left(\frac{\min(R,\epsilon^{-1})}{m}\right)+O(1).
 \tag{1}
\]
Replacing \(\chi^j\) by \((1+S/(2R))^{-1}\) gives the
same estimate, denoted \(J_{\rm soft}(R)\).
For the lower bounds integrate up to
\(D=\min(R/2,\epsilon^{-1})\).
Since \(0\le S-s\le S\), the loss from \(A\) on this
interval is at most \(C\int_0^D(\epsilon S)^2dS/S=O(1)\)
(with zero loss at the plane). This uses reality of \(w\):
\(A(0)=1\), \(A'(0)=0\). The soft factor loses at most
\(C\int_0^D(S/R)dS/S=O(1)\).
Integrate the remaining \([\log(D/S_0)]_+\) over \(\mu\);
its difference from \(M\log(D/m)\) is bounded by
\(\int|\log(S_0/m)|\,d\mu\). For the upper estimates keep
\(S\le\min(R,\epsilon^{-1})\) first. If \(R\) is the
smaller scale, the remaining soft tail costs \(O(1)\)
and the hard cutoff has none. If \(\epsilon^{-1}\) is
the smaller, on \(S\ge 2s\) the remaining tail has
\(S-s\ge S/2\) and costs \(O(1)\) by the rapid Fourier
decay. The portion with \(S<2s\) costs at most
\([\log(s/m)]_+\) before integration against \(\mu\).
The case \(\epsilon=0\) uses only the energy tail.
This proof does not replace the actual Fourier argument
by \(S\) near the \(S=s\) edge.

\section{All-sector bounds with the shared budgets}
The algebraic pair estimates of P-203 can be applied with
the modified kernels; we give their needed inequalities
to distinguish full-state control from trial optimization.
The bosonic number form remains positive, and bounded
above by \(C d\Gamma(u)\). At each \(x^-\) this follows
from exactly the plane Plancherel argument after multiplying
each mode by \(e^{-i x^-(\omega-u)}\);
then average against \(w_\epsilon\) of integral one.
For Dirac, the positive number piece and the Schur bound
on the remainder likewise hold uniformly on every slice,
giving \(-D_0N\le Q_{\mathrm{num}}\le C d\Gamma(u)+D_0N\)
with \(N\) the particle count and fixed \(D_0\).

For bosons use \(w_i=\omega_i+\omega_i^2/R\),
\(X=E+B/R\). The symmetric split \(2w_i/(w_i+w_j)\)
followed by Cauchy--Schwarz and the creation norm identity
gives
\[
 |\langle A_\epsilon\rangle|^2
 \le X\left[2\int\frac{|K_\epsilon|^2}{w_i+w_j}
                           \,di\,dj+C E\right].
\]
Here channels are summed, the commutator term is the
displayed integral, and the stimulated term has bounded
absolute-kernel Schur norm after dividing the annihilation
vector by the energy weights, just as in P-203.
The modified absolute kernel is no larger than the plane
one so the constant is uniform. Also
\(w_i+w_j\ge S+S^2/(2R)\). The integral is bounded by
\(J_{\rm soft}(R)\), with the exact \(V=S-s\) factor.

For Dirac instead use \(w_i=\omega_i-m/2+\omega_i^2/R\).
The direct-sum Cauchy--Schwarz of the electron and positron
legs gives
\[
 |\langle A_\epsilon\rangle|^2
 \le (X-m\langle N\rangle/2)
       \int\frac{\|K_\epsilon\|_{\mathrm{HS}}^2}{w_i+w_j}\,di\,dj .
\]
Each CAR creation norm is bounded by its anticommutator,
without a bosonic stimulated term. In either argument
\(\langle d\Gamma(\omega^2)\rangle\le B\) follows from
the true total \(H^2\) by positive cross terms, not by a
different state constraint. Since \(S\ge2m\), subtracting
\(m\) from \(S+S^2/(2R)\) costs at most \(2m/S^2\) in the
inverse. The integral is at most \(J_{\rm soft}(R)+O(1)\).
For a fixed upper bound \(J^+=M\mathcal L+O(1)>0\) on it,
concavity gives
\[
 -2\sqrt{(X-m\langle N\rangle/2)J^+}-D_0\langle N\rangle
 \ge -2\sqrt{XJ^+}+
      \langle N\rangle\left[\frac m2\sqrt{J^+/X}-D_0\right].
\]
Thus the possible negative number cost can be absorbed without
an \(O(1)\) error \emph{outside} the final square root.
With \(R=T_B\), \(X=E(1+1/L)\) and
\(\mathcal L\le L+\log L\), the preceding estimates give
the lower sides of the theorem, uniformly in sector count.
The Dirac bracket is eventually positive because
\(\mathcal L\to\infty\).

\section{Matching smooth trials under the full second moment}
Now take \(R=U/4\) in the smooth energy cutoff. Let \(g_R\)
be the two-particle vector with precisely the phase-matched
\(K_\epsilon\chi(S/R)/S\) amplitude in each identical channel
(with the usual \(1/\sqrt2\) normalized-pair convention),
or the ordered electron--positron amplitude with the sign
choosing negative interference. With \(\gamma=\sqrt2\)
for identical bosons and \(1\) for Dirac, respectively,
\[
 \langle 0|Q_\epsilon|g_R\rangle=-\gamma J_1(R),\qquad
 \langle g_R,Hg_R\rangle=J_2(R),\qquad
 \langle g_R,H^2g_R\rangle\le M R .
\]
The last estimate is exactly the integral of
\(|K_\epsilon|^2\chi^2\): multiplication by \(S^2\)
contains both legs' cross terms. Smoothness and compactness
in the laboratory momenta follow from the positive mass and
the smooth bound \(S\le R\); these are trial properties only.
Also \(\|g_R\|^2\le M/(2m)\) and the absolute number form
on \(g_R\) is uniformly bounded by \(\int(1+s)/S_0\,d\mu\)
times a constant, by the previous section. Use
\(t^2=E/J_2(R)\) and the vector
\(\sqrt{1-t^2\|g_R\|^2}\,|0\rangle+t\,|g_R\rangle\).
Its true mean energy is \(E\). Its second moment divided
by \(B\) is at most
\[
 \frac{E M U}{4 B J_2(R)}
  = \frac{E U}{4B\log(U/m)}(1+o(1))\le \frac14+o(1),
\]
since \(x/\log(x/m)\) is increasing for large \(x\) and
\(U\le T_B\). By (1),
\(J_1(R)=M\mathcal L+O(1)=J_2(R)+O(1)\).
The number expectation is \(O(\mathcal L^{-1})\);
the normalization loss in the interference is
\(O(\mathcal L^{-1/2})\).
Thus the matching negative value has leading coefficient
\(2\gamma\sqrt{EM}\) multiplying
\(\sqrt{\mathcal L+O(1)}\), exactly as in the theorem.
At small but nonzero second-window widths the first change
in the logarithm is therefore governed by which of the two
physical cutoffs is encountered first, not by dropping the
second-moment budget or by a transverse momentum cap.

\section{Resolving the bounded crossover in the scalar pair class}
\label{sec:bounded-crossover}
The preceding all-sector estimate determines the logarithmic
and log-log orders, not the finite term. Keep the actual scalar
kernel and true total-energy moments, and now fix
\(\tau=\epsilon T_B\in(0,\infty)\) as \(B\to\infty\). In this
section \(\mu=\mu_{\rm S}\), \(M=\mu(1)\) and \(\gamma=\sqrt2\).
Write \(I_{02}\) for the infimum restricted to the vacuum and
the two-particle sector. For \(d\ge0\) and \(b\ge0\) put
\[
\begin{split}
 C_d&=-\frac1M\int \log\!\left(\frac{S_0+d}{m}\right)d\mu,\\
 \Psi_\tau(b)&=b+
    \int_0^\infty
       \left[\frac{A(\tau x)}{1+bx}-1_{\{x<1\}}\right]\frac{dx}{x}.
\end{split}
\]
There is a unique minimizer \(b_\tau\) on the nonnegative half-line:
it is zero if \(\int_0^\infty A(\tau x)\,dx\le1\), and otherwise
it solves \(\int_0^\infty A(\tau x)/(1+b_\tau x)^2\,dx=1\).
The derivative of \(\Psi_\tau\) is one minus this integral,
strictly increasing. With the stated Fourier convention the constraint
is inactive at \(\tau\ge\pi\|w\|_2^2\), including equality.

\textbf{Scalar refinement.} At fixed \(\tau>0\) the exact pair-class
infimum satisfies
\[
 \frac{I_{02}^2}{4\gamma^2 EM}
    =\log(T_B/m)+C_E+\Psi_\tau(b_\tau)+o(1).
 \tag{2}
\]
However there are admissible vectors with only vacuum, two, and
four particles and negative values \(Q_{024}\) satisfying
\[
 \frac{Q_{024}^2}{4\gamma^2 EM}
    =\log(T_B/m)+C_0+\Psi_\tau(b_\tau)+o(1).
 \tag{3}
\]
The gap \(C_0-C_E=M^{-1}\int\log(1+E/S_0)\,d\mu\) is strictly
positive. Consequently the best vacuum-plus-pair ansatz does
not attain the full scalar infimum to bounded-term accuracy,
even if its pair is optimized without a momentum cutoff. We do
not need an all-sector argument for (2)--(3). Section~\ref{sec:all-sector-finite} gives
the matching all-sector bound and includes the other spins.

\paragraph{The actual soft integrals.}
Let \(T=T_B\) in this section and \(L=\log(B/(mE))\) as above.
For \(W=S+d+bS^2/T\), write
\[
 J=\int d\mu\int_{S_0}^{\infty}\frac{A(\epsilon(S-s))}{W}\,dS,
 \qquad J_q=\int d\mu\int_{S_0}^\infty
      \frac{S^q A(\epsilon(S-s))}{W^2}\,dS,\quad q=0,1,2 .
\]
For \(d\) fixed and \(b\) in a compact nonnegative interval,
\[
 \begin{aligned}
 \frac JM &=\log(T/m)+C_d+\Psi_\tau(b)-b+o(1),\\
 \frac{J_2}{MT}&=\int_0^\infty\frac{A(\tau x)}{(1+bx)^2}\,dx+o(1),\\
 J_0&=O(1),\qquad J=J_1+dJ_0+bJ_2/T .
 \end{aligned}
 \tag{4}
\]
Indeed one can replace \(A(\tau(S-s)/T)\) by \(A(\tau S/T)\)
in the first integral with \(o(1)\) error: up to \(2T\) the
bounded derivative costs \(O((s/T)\log(2T/m))\); above \(2T\)
where \(S>2s\) use rapid derivative decay on arguments between
\(\tau S/(2T)\) and \(\tau S/T\). The remaining region has
\(s\ge T\), bounded cost \(\log(s/m)\) per \(\mu\)-point, and
vanishing integral. Use \(W\ge S\) in these estimates.
Subtract \(1_{\{S<T\}}/(S+d)\) and scale \(S=Tx\) in
the difference integral. At small \(x\) its integrand is bounded
by \(C(x+1)\), using \(A(\tau x)=1+O(x^2)\); at infinity it
is integrable by rapid decay. The subtracted integral gives
\(\log(T/m)+C_d+o(1)\) after averaging, since \(\mu\) has finite
first \(S_0\)-moment. For \(J_2/T\) the region \(S>2s\) admits
rapid decay in \(S/T\), while the other region is bounded by
\(2s/T\) per \(\mu\)-point. Dominated convergence gives the
second formula. These bounds also establish uniformity on
compact \(b\)-intervals; the last identity is exact. In
particular \(J_1/(ML)\to1\).

\paragraph{The exact restricted infimum.}
For the pair component of a normalized vacuum-plus-pair vector
let \(n\) be its squared norm. Positivity of the scalar number
form and weighted Cauchy--Schwarz give the magnitude bound
\[
 -\langle Q_\epsilon\rangle \le
       2\gamma\sqrt{J(1-n)(E+bB/T+dn)}.
\]
For \(d=E\) the product on the right is at most \(E+bB/T\)
for all \(n\in[0,1]\). Since \(B/T=E/L\), (4) at \(b=b_\tau\)
proves one side of (2).

For a matching vector choose the true two-particle amplitude
\(g=K_\epsilon/W\) with negative interference, and coefficient
\(t^2=E/J_1\) before vacuum normalization. Set \(d=E\);
choose \(b=b_B\to b_\tau\) with
\(EJ_2/(B J_1)\le 1-L^{-1/2}\). Such a choice exists:
if the ratio at \(b=0\) exceeds this threshold, use a root
between zero and a sufficiently large fixed \(b\);
(4) gives uniform convergence of the ratio to the strictly
decreasing integral defining \(b_\tau\).
If it does not exceed the threshold use \(b=0\).
All limits of this prescription obey
\(b_B J_2/(MT)\to b_\tau\), including the inactive regime.
The square of the negative interference divided by
\(4\gamma^2 E\) is then
\[
   (1-EJ_0/J_1)\frac{J^2}{J_1}
       =J+b_BJ_2/T+o(1).
\]
The terms \(EJ_0\) cancel in this expansion, but the \(E\)
inside \(J\) still shifts \(C_E\).
The number expectation is \(O(L^{-1})\):
on \(g\), \(\langle d\Gamma(u)\rangle
\le\int s/S_0\,d\mu\), and the true averaged number form is
bounded by a constant times \(d\Gamma(u)\). Hence the
number contribution changes the normalized square by \(o(1)\).
All energy bounds use \(S\) and \(S^2\) on the real pair.

\enlargethispage{3\baselineskip}
\paragraph{Why the four-particle sector matters.}
Set \(d=0\), use the same slack prescription for \(b_B\), and write
\(D^\dagger(g)\) for pair creation with kernel \(g/\sqrt2\);
\(D^\dagger(g)|0\rangle=g\) in the normalized two-particle
convention. In the formulas below take \(g=K_\epsilon/W\) with
positive kernel overlap and put the actual interference sign in
the trial,
\[
 \Psi=\frac{|0\rangle-tg+(t^2/2)(D^\dagger(g))^2|0\rangle}
              {\big\||0\rangle-tg+(t^2/2)(D^\dagger(g))^2|0\rangle\big\|},
 \qquad t^2=(E-L^{-3/2})/J_1 .
\]
Let \(G=(D^\dagger(g))^2|0\rangle\) and \(n_g=\|g\|^2=J_0\).
We use the commutator and energy contractions
\[
\begin{split}
  \|G\|^2&=O(1),\\
  \langle G,HG\rangle&=4n_g J_1+O(1),\\
  \langle g,D(K_\epsilon)G\rangle&=2n_g J+O(1),\\
  \|HG\|^2&=O(T).
\end{split}
 \tag{5}
\]
For clarity, \(G=\sqrt6\,{\rm Sym}(g\otimes g)\).
Among the three pair partitions of four labels, one gives the
disconnected terms in (5): \(2n_g^2\) for the norm, \(4n_gJ_1\)
for the energy, and \(2n_gJ\) for the annihilation overlap.
The remaining two partitions give matrix traces with the
one-particle kernels \(g g^*\). For the energy the term in each
single leg is bounded by \(|{\rm Tr}(\omega(gg^*)^2)|=O(1)\);
for the annihilation it is bounded by
\(|{\rm Tr}(K_\epsilon^*g g^*g)|=O(1)\).
These trace bounds are uniform: \(\|g\|_{\rm HS}^2=n_g=O(1)\);
\(\|K_\epsilon\|_{\rm op}\) and \(\|\omega g\|_{\rm op}\)
are uniformly bounded by the absolute-kernel Schur estimate.
In fact \(|K_\epsilon|\) is dominated by
\(C\sqrt{uv}|F(u+v)G(p+q)|\) in the scalar momentum
variables, with bounded row and column integrals, and
\(\omega_i/W\le1\). Trace multiplication then bounds the
connected terms by a bounded operator factor and Hilbert--Schmidt
factors. These are estimates for the actual physical kernel,
not separability assumptions about the two emitted particles.
Finally symmetrization commutes with the total four-particle
energy and is a contraction, so
\(\|HG\|^2\le6\|H(g\otimes g)\|^2
 =12(n_g J_2+J_1^2)=O(T)\).
In particular all four-particle energy cross terms are kept.

The squared normalization is \(1+t^2n_g+O(t^4)\).
The mean energy is \(t^2 J_1+O(L^{-2})\): the disconnected
four-particle contribution cancels the order-\(t^2 n_g\)
normalization correction, by (5). The \(L^{-3/2}\) reserve
therefore enforces the mean cap. The true second moment is
at most \(t^2J_2+O(T/L^2)\); the specified slack of order
\(B/\sqrt L\) is larger than this correction. The number
form contributes \(O(L^{-1})\), by the pair \(d\Gamma(u)\)
bound and its four-particle analogue via the commuting
symmetrizer. The two-to-four interference similarly cancels
the vacuum normalization loss in the zero-to-two term:
the total pair expectation is
\[
 -2\gamma tJ+O(t^3+t^5 J)
\]
after normalization. Therefore the squared normalized value
is \(M^{-1}(J+b_B J_2/T)+o(1)\) by (4) with \(d=0\);
the small mean-energy reserve changes it by \(o(1)\).
The window decay gives finite energy norms at each \(B\); the slack
allows smooth compact momentum approximation within both caps.
An \(o(1/L)\) mean reserve suffices for the pair trial as well.
\section{The bounded crossover over all sectors}
\label{sec:all-sector-finite}
The four-particle benchmark in (3) actually attains the full scalar
infimum through the finite term. An energy-dependent completion of
squares recovers the \emph{total} squared-energy cost without a
factor lost in splitting it between the two legs. The same argument
covers the charge-neutral Dirac and physical Proca cases.

Use the applicable measure \(\mu_X\) and its mass \(M_X\)
(including the three scalar channels for Proca), and in this section
write \(C_{0,X}=-M_X^{-1}\int\log(S_0/m)\,d\mu_X\).
Use \(\gamma_X=\sqrt2\) for the scalar channels and \(1\) for the
ordered Dirac pair. Along any joint path \(B\to\infty\), \(\epsilon\to0\),
including the plane, the exact normalized finite correction is
\[
  \frac{I_X(E,B;\epsilon)^2}{4\gamma_X^2 E M_X}
     = \log(T_B/m)+C_{0,X}+\min_{b\ge0}\Psi_{\epsilon T_B}(b)+o(1).
 \tag{6}
\]
Here \(\Psi_0(b)=b-\log b\) for \(b>0\), with minimum \(1\) at \(b=1\);
the value at \(b=0\) is infinite. At large ratio the minimum is
\(\Psi_1(0)-\log(\epsilon T_B)\), so (6) is then naturally written
with \(\log(\epsilon^{-1}/m)\), not \(\log(T_B/m)\).
The soft profile and its inactive-budget threshold are common
to the three spins. The mass-shell term \(C_{0,X}\) depends on the measure.
No hard support restriction or assumption of approximately Gaussian
states enters the lower bound.

\paragraph{A square with true total \(H^2\).}
Let \(h_i=\omega_i\), \(S_{ij}=h_i+h_j\). First consider
one or more scalar species, writing the pair form with
\(\int K_{ij}a_i^\dagger a_j^\dagger\,di\,dj\) and its adjoint.
This is the \(\gamma_X=\sqrt2\) convention for normalized
two-particle vectors. Put \(d_*=0\) for the scalar channels.
For two positive-energy multipliers \(\lambda>0,\ \beta\ge0\),
and a constant \(\kappa\) chosen below, set
\[
 \begin{aligned}
 c_\lambda&=d_*+\kappa/\lambda,\qquad
 W_i(P)=h_i[\lambda+\beta(P+h_i)]-c_\lambda,\\
 D_{ij}(P)&=S_{ij}[\lambda+\beta(P+S_{ij})]-2c_\lambda .
 \end{aligned}
\]
Here \(P\) is the energy of the spectator Fock state. For large
\(\lambda\), \(W_i>0\) and \(D_{ij}\) is at least half its
unsubtracted positive expression since \(h_i\ge m\).
Let \(B_i=a_i+\int a_j^\dagger f_{ij}(H)\,dj\), with
\(f_{ij}(P)=2K_{ij}/D_{ij}(P)\).
The annihilation term in \(\int\|\sqrt{W_i(H)}B_i\psi\|^2\,di\)
is exactly the expectation of
\(\lambda H+\beta H^2-c_\lambda N\), where \(N\) is particle count.
Indeed after annihilating a particle \(i\), the remaining free energy
is \(H-h_i\) in the diagonal occupation representation; summing
\(h_i[\lambda+\beta H]\) over the removed particles counts
\emph{all} cross terms of \(H^2\).

In the cross term the square weight at creation of \(j\) is
\(W_i(H+h_j)\). Since the two creators commute,
the symmetric coefficient is \(D_{ij}(H)f_{ij}(H)/2=K_{ij}\);
the cross term is exactly the physical pair expectation,
with the real second-window multiplier still in \(K\).
There is no residual term proportional to the spectator energy.

For the creator square write
\(\sqrt{W_i(H)}a_j^\dagger f_{ij}(H)
=a_j^\dagger v_{ij}(H)\),
with \(v_{ij}(P)=\sqrt{W_i(P+h_j)}f_{ij}(P)\).
In its norm expansion the vacuum contraction is
\(\int\|v_{ij}(H)\psi\|^2\,di\,dj\).
Symmetrization gives it the constant numerator two and
denominator \(D_{ij}(H)\), integrated against \(|K_{ij}|^2\).
Monotonicity in \(H\) bounds it by
\(2\int |K_{ij}|^2/D_{ij}(0)\,di\,dj\).
For the other contraction the pull-through formula is
\(a_l v_{ij}(H)=v_{ij}(H+h_l)a_l\).
Both factors in each resulting inner product have
\[
 \sup_{P\ge0}|v_{ij}(P)|
     \le C_m |K_{ij}|/\sqrt\lambda
\]
with a constant independent of \(\kappa\) once \(\lambda\)
is large enough. Integrating twice against the absolute
kernel Schur bounds this term in absolute value by
\((C/\lambda)\int\|a_j\psi\|^2\,dj=(C/\lambda)\langle N\rangle\).
The scalar Schur bound follows from the integrability of
\(\sqrt{uv}|F(u+v)G(p+q)|\) in either single-leg variable,
uniformly in the other leg; absolute values of the
additional window multiplier do not increase it.
Thus for \(\kappa\ge C\) the extra contraction is absorbed
by the subtracted number term. The nonnegative scalar number
form can be kept or dropped. In Proca apply the same square
after the exact momentum-local equivalence of Section 2;
the finite channel index changes only the measure and Schur
constants, not the total Hamiltonian or its square.

\paragraph{Dirac signs and the uniform bound.}
Write \(a^\dagger,b^\dagger\) for electron and positron creation
and use the ordered kernel \(K_{ij}a_i^\dagger b_j^\dagger\).
Use a pair of square families, one starting with \(a_i\) and
one with \(b_j\). Their added creators have coefficients
\(K_{ij}/D_{ij}(H)\) multiplying \(b_j^\dagger\), and
\(-K_{ij}/D_{ij}(H)\) multiplying \(a_i^\dagger\), respectively,
with the coefficient on the right in each case. Moving the
second pair into electron--positron order cancels its minus
sign. The two cross terms add to the actual pair term because
their weights sum to \(D_{ij}(H)\). The two vacuum contractions
likewise sum to \(\int |K_{ij}|^2/D_{ij}(H)\) in the operator
expectation, with no factor two. The CAR reverse the sign
of the additional contraction, but the same absolute bound
applies without presuming positivity for that energy-dependent
kernel. Indeed the finite spin blocks have absolute Schur
bound by the decay of \(F(u+v)G(p+q)\) with the polynomial
factor estimated by \(C(u+v)\), by the projected spin norm
of Section 2. Choose \(d_*=D_0\) from the actual lower bound
\(Q_{\rm num}\ge-D_0 N\). This part of the square absorbs that
number cost; \(\kappa/\lambda\) separately absorbs the
additional contraction. All manipulations are in the
charge-neutral comparison when evaluating the target infimum.

One may prove these identities first with symmetric compact
cutoffs in the pair kernel only, not in the annihilation
weights. This keeps the diagonal energy identity exact.
They are form identities on the finite-sector smooth core,
where pull-through follows from the sum of one-particle
energies; the vacuum integrals converge on removing the cutoff,
and the pair form converges on this core. The contraction
bounds are uniform in the cutoff. In both statistics the
unsubtracted denominator is \(\lambda S+\beta S^2\) at zero
spectator energy. Restoring \(2c_\lambda\) in its inverse costs
\(O(c_\lambda/\lambda^2)\int |K|^2/S^2=O(\lambda^{-2})\)
uniformly since \(S_0\ge2m\) and \(\mu_X\) is finite.
Consequently the true all-sector bound is
\[
 \langle Q_\epsilon\rangle\ \ge\
  -\lambda E-\beta B
  -\frac{\gamma_X^2}{\lambda}
       \int d\mu_X\int_{S_0}^\infty
          \frac{A(\epsilon(S-s))}{S+(\beta/\lambda)S^2}\,dS
  -O(\lambda^{-2}).
 \tag{7}
\]
It has the exact sum-energy denominator and uses no particle-number
estimate on a near-optimal state.

\paragraph{Optimization and matching states.}
Choose \(\beta/\lambda=b_\tau/T_B\), where \(b_\tau\) minimizes
\(\Psi_\tau\). With \(J\) the integral in (7), minimize the
two leading inverse-multiplier terms at
\(\lambda=\gamma_X\sqrt{J/(E+b_\tau B/T_B)}\).
This is of order \(\sqrt L\). Formula (4) with \(d=0\) and
the applicable \(\mu_X\) gives one side of (6); the error
\(O(\lambda^{-2})\) changes the normalized square by \(o(1)\).
For \(\tau_B=\epsilon T_B\to\tau>0\), the proof of (4) works
on a compact neighborhood of \(\tau\).
For \(\tau_B\to0\), use \(b\) in a compact neighborhood of the
positive optimum \(1\). The denominator supplies the integrable
tail even at \(A=1\). To replace \(S-s\) by \(S\) in these
limits, first restrict \(S\le R T_B\) for fixed large \(R\),
using the bounded derivative and finite \(s\)-moment there,
then use the soft tail \(O(R^{-1})\) for each of \(J\) and
\(J_2/T_B\). The limiting integral in \(\Psi_0\) is
\(-\log b\), and the budget integral tends to \(1/b\).
These arguments give the endpoint by the same optimization.

The scalar four-particle construction giving the matching
side is (3), with the same proof for three color channels.
For Dirac take instead \(D^\dagger(g)=\int g_{ij}a_i^\dagger
b_j^\dagger\,di\,dj\), with the true ordered kernel divided
by \(S+b S^2/T_B\), and the same trial with amplitude \(t\).
In the sector with two electrons and two positrons the squared
pair creation vector is, up to its global ordering sign,
\(2(\mathcal A_e\mathcal A_p)(g\otimes g)\) in regrouped
tensor notation, where each \(\mathcal A\) is the orthogonal
antisymmetrizer of its two like-charge slots. Expanding the
two antisymmetrizers, the identity and double swap give the
disconnected terms \(2J_0^2\) in norm and \(4J_0J_1\)
in energy; the single swaps are connected terms. Their
energy traces are bounded by the same Hilbert--Schmidt factors
and the operator norms of \(h_e g\) and \(g h_p\), both bounded
by the physical absolute kernel since \(h_e,h_p\le S\).
The pair interference with the two-particle component has
disconnected term \(2J_0J\) and connected trace bounded
by \(\|K\|_{\rm op}\) and the Hilbert--Schmidt norm of \(g\).
The total squared-energy estimate follows as before since
the two antisymmetrizers commute with it. The Dirac number
expectation is \(O(L^{-1})\) since both \(N\) and \(d\Gamma(u)\)
have bounded unscaled moments in these trial components.
Thus the same normalization cancellations and budget slack
prove the matching energy value, with the ordered-pair
factor \(\gamma_X=1\).
When \(\tau_B\to0\), the trial choice \(b_B\) can be made
in a fixed neighborhood of \(1\) by bracketing its second
moment ratio \(1/b\) on either side of \(1\), with the same
slack. The plane trials are approximated on the form core
as well, since \(b_B>0\) ensures finite pair energy moments
even without longitudinal Fourier decay from \(w_\epsilon\).

\paragraph{Window-dominated paths.}
For \(\epsilon T_B\to\infty\), write \(U=1/\epsilon\) and choose
\(b=0\) (so \(\beta=0\)). In (4) scale by \(U\) instead of \(T_B\),
and use ratio one in the window. Then
\(J/M_X=\log(U/m)+C_{0,X}+\Psi_1(0)+o(1)\),
\(J_1/(M_X\log(U/m))\to1\), and \(J_2=O(U)\).
In the four-sector trial use the mean reserve
\(\log(U/m)^{-3/2}\) instead of \(L^{-3/2}\).
The squared-energy cost is \(O(EU/\log(U/m))=o(B)\):
indeed \(U/T_B\to0\), \(T_B/\log(T_B/m)\sim B/E\);
compare the ratio of \(x/\log(x/m)\) at \(x=U,T_B\),
splitting at \(U=\sqrt{mT_B}\). Thus the second cap is inactive
and all normalization and Schur estimates apply with the
window logarithm replacing \(L\). The minimum profile for
\(\epsilon T_B\) large is exactly the \(b=0\) value stated
above, by change of variables. For finite positive ratios
the minimum value is continuous, by dominated convergence
on compact ratio neighborhoods and the scalar minimizer
condition. At ratio zero the minimizing \(b\) tends to one,
by bracketing the derivative at two positive \(b\)'s and using
the soft tail. Every sequence of ratios has a subsequence
tending to a positive finite ratio, zero, or infinity.
The preceding estimates in those three regimes prove the
joint-path assertion (6).

\section*{Data and code availability}
No empirical datasets were used. The accompanying source and diagnostic scripts are provided in the reproducibility package. Finite-dimensional diagnostic checks do not establish the continuum estimates; the continuum argument is analytic.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}